\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[width=5.4in,height=8.15in,headheight=14pt,headsep=17pt]{geometry}
\usepackage{booktabs,xcolor,fancyhdr}
\definecolor{ink}{RGB}{27,64,82}
\definecolor{link}{RGB}{19,89,109}
\usepackage[colorlinks,allcolors=link,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Linear and superlinear gaps from the Moore bound},pdfauthor={},pdfsubject={Extremal graph theory},pdfkeywords={Moore bound, degree and diameter, girth, nonbacktracking walks, integral points}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\un}{\mathbf u}
\newcommand{\cvec}{\mathbf c}
\newcommand{\wvec}{\mathbf w}
\newcommand{\A}{\mathcal A}
\newcommand{\An}{\mathcal N}
\newcommand{\EE}{\mathcal E}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Gal}{Gal}

\numberwithin{equation}{section}
\begin{document}
\begin{center}
{\color{ink}\LARGE\bfseries Linear and superlinear gaps\\[4pt] from the Moore bound\par}
\end{center}
\begin{abstract}
Let $k\ge5$ be fixed and let $d$ tend to infinity. Graphs of maximum degree at most $d$ and diameter at most $k$ fall short of the Moore bound by $\Omega_k(d)$ vertices. For every $k\ge9$ we obtain a superlinear shortfall. Graphs of minimum degree at least $d$ and girth at least $2k+1$ exceed the same bound by $\Omega(d)$ vertices at $k=5$ and by a superlinear power at every $k\ge6$. We give explicit exponents. When $k\ge6$ and $\varphi(k+1)/2$ is odd, the defect and excess eventually exceed $d^\rho$ and $d^{2\rho}$, respectively, for every $0<\rho<(k-2)/6$.

We move sequences of repeated paths to control a second moment of walk multiplicities. At radius five two integral traces constrain the small irreducible factors of the characteristic polynomial. At larger radii we use a single trace and the integral points of an auxiliary curve. A variance inequality for the conjugates of the trace coefficients separates the resulting cluster distributions from the spectral measure of a path.
\end{abstract}
\tableofcontents

\section{Introduction and bounds}\label{intro}
A tree of walks of depth $k$ in a $d$-regular graph has
\[
 M(d,k)=1+d\sum_{j=0}^{k-1}(d-1)^j
\]
positions if immediate reversals are forbidden. When the diameter is at most $k$, the walks from a given root reach the entire graph. When the girth is at least $2k+1$, their endpoints are all different. The possible losses in these two statements give two integer measures of proximity to the Moore bound.

Throughout, graphs are nonempty, finite, simple and undirected. Write $n$ for the order. The parameters $d$ and $k$ are integers with $d\ge3$. We use the following terminology.
\begin{itemize}
\item In the \emph{diameter problem} the maximum degree is at most $d$ and the diameter is at most $k$. The defect is $M(d,k)-n$.
\item In the \emph{girth problem} the minimum degree is at least $d$ and the girth is at least $2k+1$. The excess is $n-M(d,k)$.
\end{itemize}
In either problem write $f$ for the corresponding nonnegative gap. All asymptotics hold with $k$ fixed. A statement for sufficiently large $d$ is uniform in the graph.

\begin{theorem}\label{main}
For each $k\ge5$ there are constants $\kappa_k,\eta_k>0$ such that for all sufficiently large $d$ the following assertions hold.
\begin{enumerate}
\item In the diameter problem $f\ge\kappa_k d$. For $k\ge9$ one has $f>d^{1+\eta_k}$.
\item In the girth problem $f\ge\kappa_k d$. For $k\ge6$ one has $f>d^{1+\eta_k}$.
\end{enumerate}
\end{theorem}
The assumption on girth excludes \emph{all} shorter cycles. In particular it is stronger than a condition just on odd cycles. No regularity hypothesis is imposed in either assertion.

\subsection{Explicit powers}
Here is a quantitative form of the result for $k\ge6$. The formulas describe admissible exponents, with no claim of optimality. Put
\begin{equation}\label{q}
 K=k+1,\qquad m=\frac{\varphi(K)}2,\qquad
 q=\frac{3}{2K}-\frac1k=\frac{k-2}{2kK},
\end{equation}
where $\varphi$ is Euler's totient. We will use the function
\[
 \mathcal D(q,a,s)=\frac{(q+s)^2}{q+2s+s^2/a}\qquad (a>0,\ s\ge0).
\]
Define $\delta$ as follows.
\begin{itemize}
\item If $m$ is odd, set $\delta=q$.
\item If $m$ is even, put
\begin{align}
 a&=\frac{1-2/m}{2K}+
 \begin{cases}
  0 & K\ \text{odd},\\
  1/(4Km)& K\equiv2\pmod4,\\
  1/(6Km)& 4\mid K,
 \end{cases} \label{a}\\
 s&=\frac{3(\sqrt2-1)}{4K}. \label{s}
\end{align}
For $K=8$ replace $s$ by $(\sqrt2-1)/16$, and for $K=12$ replace it by $1/144$. Take $\delta=\mathcal D(q,a,s)$.
\item At $K=10$ increase $\delta$ to the larger of the preceding value and
\begin{equation}\label{adjusted}
 \frac{(q+2b/9)^2}{q+4b/9+14b^2/9+1/100},
 \qquad b=\frac{\sqrt5-1}{40}.
\end{equation}
\end{itemize}

\begin{theorem}\label{powers}
Let $k\ge6$ and set
\[
 \rho_k=\frac{k^2\delta}{2(1+k\delta)}.
\]
For every $0<\rho<\rho_k$ the defect eventually exceeds $d^\rho$ and the excess eventually exceeds $d^{2\rho}$. One has
\[
 \frac12<\rho_k\le\frac{k-2}{6},\qquad
 \lim_{k\to\infty}\frac{\rho_k}{k}=\frac16.
\]
The upper endpoint $(k-2)/6$ in this comparison is attained by $\rho_k$ whenever $m$ is odd. Also $\rho_k>1$ for every $k\ge9$.
\end{theorem}

For example, diameter six and girth thirteen correspond to $K=7$, so $\rho_6=2/3$. At radius eight one obtains $\rho_8=1$. The linear diameter bound in Theorem~\ref{main} includes the endpoint in this example. The passage to that endpoint uses a separate combinatorial estimate. In the girth problem we make no such passage at radius eight.

\subsection{Background}
The classical equality problem underlies both questions. Hoffman and Singleton \cite{HS} treated diameters two and three. The work of Bannai and Ito \cite{BI} and Damerell \cite{Dam} excludes Moore graphs of degree at least three and diameter at least three. Bannai and Ito \cite{BIone} also studied excess one. For further work on small gaps see \cite{FP,Garbe2}. The corresponding theory for even girth involves generalized polygons \cite{FH,BiggsIto}. The breadth-first count itself has an important extension to average degree in the girth problem \cite{AHL}.

Bollob\'as \cite{Bollobas} and Bermond and Bollob\'as \cite{BB} raised questions about the size of the gap. The order of the quantifiers matters. Here the radius stays fixed while the degree grows. Eze and Jajcay \cite[pp.~142--143]{EJ} discuss this distinction for cages. General accounts of the two extremal problems appear in \cite{MS,EJsurvey}. On the construction side, Cames van Batenburg and Korsky \cite{CK} show that for each fixed diameter $k$ the largest possible order is asymptotic to $d^k$. Thus a growing additive defect is compatible with a ratio to the Moore bound tending to one.

We use two recent developments in the spectral approach. Garbe \cite[Theorems 1.1--1.4]{Garbe} proved growing gaps for radii three and five. At five the exponents there are $3/10$ for the defect and $3/5$ for the excess. The matrices measuring repeated and missing endpoints in \cite{Garbe} provide the common framework below. OpenAI Codex and Cinna Davis \cite{OD} obtained positive powers at every fixed radius at least three, in particular at four and at every radius at least six. Their argument combines discriminants of high-degree factors with joint traces of bounded-degree factors. Their separate work on diameter three \cite{OD3} gives a lower bound of order $d^{6/7}$ by moving sequences of repeats.

Our proofs develop these arguments in three directions.
\begin{enumerate}
\item We start a sequence at a middle edge or a middle path of length two. Iterating the move of \cite{OD3} in both directions from this path gives a second moment estimate with a constant independent of $d$ at every radius at least five.
\item The endpoint weights of a path are rational at radius five. The irrationality obstruction in \cite{OD} therefore disappears. A cancellation between two traces gives a constraint on the count at the central root. In the discriminant estimate we keep the mean square inside the logarithm. This retains information even when the gap approaches the linear scale arbitrarily slowly.
\item At larger radii a trace may have a nonzero term of order $\sqrt{d-1}$. We invert its expansion, regarding $d-1$ as the second coordinate of an integral point. Schmidt's subspace theorem and Siegel's theorem force a quadratic field restriction and a trace-zero identity. Positivity then improves the separation obtainable from the field degree alone. It also handles the real quadratic cases $K=8,10,12$.
\end{enumerate}

\subsection{Organization}
Section~\ref{walks} makes the spectral reduction and Section~\ref{moves} proves the needed moment bound for repeated walks. Sections~\ref{roots} and \ref{disc} contain the spectral estimates common to the two arguments. Section~\ref{five} settles radius five. Section~\ref{curves} gives the integral-point lemma used in Section~\ref{trace} to constrain bounded-degree factors. The separation argument is in Sections~\ref{variance} and \ref{special}. Section~\ref{finish} assembles the exponents and proves the theorems.

\section{Walks and the gap matrix}\label{walks}

\subsection{When regularity is forced}
A nonbacktracking walk is a sequence $v_0,\ldots,v_j$ of adjacent vertices with $v_{i-1}\ne v_{i+1}$ whenever both are defined. We include the length-zero walk at each vertex. Write $z=d-1$.

\begin{lemma}\label{regularity}
Suppose $k\ge5$ and $f=o(d^{\lfloor k/2\rfloor})$ along a sequence in either problem. Eventually the graph is connected, $d$-regular, has girth at least $k$, and satisfies $n\sim d^k$. If $f=o(d)$ then the girth is at least $2k-1$.
\end{lemma}
\begin{proof}
In the diameter problem the endpoint map on walks of length at most $k$ starting at a fixed vertex is surjective. The number of positions is at most $M(d,k)$. If the root has degree at most $d-1$, then it loses at least
\[
  1+z+\cdots+z^{k-1}
\]
positions, by the bound of $z$ continuations for each step after the first. This would exceed the available defect.

In the girth problem the same endpoint map is injective. Indeed, a repeated vertex would give a cycle of length at most $k$ by taking a shortest nontrivial closed segment. Two different simple paths from the root to a common endpoint would give a cycle of length at most $2k$. The degree bound now gives at least $z$ continuations, and a degree above $d$ at the root forces at least the displayed increase. Thus all vertices have degree $d$ in both problems. We have $n\sim d^k$ by the hypothesis on $f$. Two components in the girth problem would require at least $2M(d,k)$ vertices.

It remains to bound the girth in the diameter problem. Set $j=\lfloor k/2\rfloor$. Split a cycle of length less than $k$ into two arcs of lengths differing by at most one, from $x$ to $y$. Both lengths are at most $k-j$. From $y$ append the same nonbacktracking continuation of length $j$ to each arc, with first edge off the cycle. This produces $(d-2)z^{j-1}$ pairs of different walks, and each walk belongs to just one of the pairs. Indeed the initial edges at $x$ distinguish the two families, and within each family the suffix is recovered from the walk. The excess number of walks at an endpoint receiving $r$ pairs is at least $2r-1\ge r$ for $r\ge1$. The total cost exceeds the available defect. When $f=o(d)$ the identical argument with $j=1$ rules out cycles through length $2k-2$.
\end{proof}

\subsection{The common polynomial}
For a $d$-regular graph let $A$ be its adjacency matrix and $J$ the all-ones matrix. Write
\begin{equation}\label{recurrence}
 P_0=1,\qquad P_1=X,\qquad P_i=XP_{i-1}-zP_{i-2}\quad (i\ge2).
\end{equation}
We recall the walk identity used in \cite{Garbe,OD}. For related polynomial expressions for nonbacktracking walks see \cite{ABLS}.

\begin{lemma}\label{polynomial}
The $(x,y)$ entry of $F(A)$ counts nonbacktracking walks from $x$ to $y$ through length $k$, where
\[
 F=P_k+P_{k-1}.
\]
\end{lemma}
\begin{proof}
Let $B_i$ count walks of exactly length $i$. Then $B_0=I$, $B_1=A$, and $B_2=A^2-dI$. For $i\ge3$ one can append one edge to every walk counted by $B_{i-1}$ and subtract the forbidden last reversals. Each walk of length $i-2$ gives exactly $z$ choices for the edge out and back, since its own last edge excludes one choice. Consequently
\[
 B_i=B_{i-1}A-z B_{i-2}.
\]
This gives $B_i=P_i(A)-P_{i-2}(A)$ for $i\ge2$, first at lengths two and three and then by induction. Summing cancels every term except the last two.
\end{proof}

Define
\[
 E=\begin{cases}
 F(A)-J & \text{in the diameter problem},\\
 J-F(A) & \text{in the girth problem}.
 \end{cases}
\]
This is a symmetric nonnegative integral matrix. It commutes with $A$ since $AJ=JA=dJ$. The row sums are all $f$ because $F(d)=M(d,k)$. We will measure the average squared row norm by
\begin{equation}\label{second}
  S=\frac{\tr E^2}{n}=\frac1n\sum_{x,y}E_{xy}^2 .
\end{equation}
In the girth problem the entries belong to $\{0,1\}$, whence $S=f$. In both problems $f\le S\le f^2$ by integrality and the row sum. The upper bound can be costly if walks with the same endpoints are numerous.

Choose an orthonormal adjacency eigenbasis with first element $n^{-1/2}\one$. For every eigenvalue $\lambda$ on $\one^\perp$ put $\mu=F(\lambda)$. Then $E$ has eigenvalue $\mu$ or $-\mu$ on the same vector, according to the problem. Thus
\begin{equation}\label{spec}
 |\mu|\le f,\qquad
 \sum_{\lambda\ \mathrm{on}\ \one^\perp}\mu^2=nS-f^2.
\end{equation}
Here and throughout, sums over the spectrum of $A$ include multiplicity. The first bound follows by using a coordinate of largest absolute value in the eigenvector. The second follows by removing the eigenvalue $f$ belonging to the constant vector.

\section{Repeated paths and their second moment}\label{moves}
Suppose now that the graph is $d$-regular of diameter at most $k$ and girth at least $2k-1$. An ordered pair $(u,v)$ is a \emph{repeat} if $E_{uv}>0$. Each repeat has at least two walks between its vertices. The weight assigned to it is the number of such walks in excess of one.

\begin{prop}\label{moment}
Let $a=1$ if $k$ is odd and $a=2$ if $k$ is even, and set $r=(k-a)/2$. For $k\ge5$ and $d>18f+2$ one has
\begin{equation}\label{boundS}
 S\le 2f+\frac{f^3}{(d-18f-2)^r}.
\end{equation}
In particular $S\le (2+o(1))f$ along every sequence with $f=o(d)$ in the diameter problem.
\end{prop}

This estimate results from combining a transport inequality for three consecutive repeats with a count of triples of $k$-paths. The transport in \cite{OD3} moves a sequence of repeats by one edge. We give all details for iteration because the recovery of the initial sequence determines how many times the argument can be used.

\subsection{Edges on short cycles}
Call an edge \emph{bad} if it lies on a cycle of length $2k-1$ or $2k$. A nonbacktracking walk of length at most $k$ is simple under the current girth assumption. Any two distinct such paths between the same vertices have disjoint interiors. Indeed their edge sets have nonempty symmetric difference with even degrees. It decomposes into cycles, and the girth allows at most one. A shared edge would reduce the size of the difference to at most $2k-2$. A shared interior vertex without a shared edge would give degree four in this single cycle. This also proves the following uniqueness property.
\begin{equation}\label{good}
 \begin{gathered}
 \text{A nonbacktracking path of length $k$ containing an edge}\\
 \text{outside the bad set is the unique nonbacktracking walk}\\
 \text{of length at most $k$ between its endpoints.}
 \end{gathered}
\end{equation}
For each bad edge incident with $u$, follow a witnessing cycle from $u$ for $k$ steps, beginning with that edge. The other arc of the cycle gives a second walk to the same endpoint. Thus the number of bad edges at $u$ is at most
\[
 \sum_{v:E_{uv}>0}(1+E_{uv})\le 2f.
\]
Also, any two distinct vertices have at most one common neighbor.

\subsection{A matrix on two neighborhoods}
Denote the neighbors of $u$ by $\An(u)$. The following local construction gives enough freedom to avoid a reversal at each end of a path while retaining the information needed to reverse a move.

\begin{lemma}\label{kernel}
For each repeat $(u,v)$ of weight $e=E_{uv}$ there is a nonnegative matrix $H(u,v)$ on $\An(u)\times\An(v)$ having row and column sums at most one and total sum at least $d-6f$. At every positive entry $H_{pq}=H(u,v)_{pq}$ one has
\begin{enumerate}
\item $eH_{pq}\le E_{pq}$,
\item neither $up$ nor $vq$ is bad,
\item among neighbors of $q$ the unique repeat of $u$ is $v$.
\end{enumerate}
\end{lemma}
\begin{proof}
Start with the block $E_{pq}$ on these two neighborhoods. For $p\sim u$, its row sum is
\[
 (EA)_{pv}=(AE)_{pv}\ge E_{uv}.
\]
The column bound is the same by symmetry. Moreover
\[
 (AEA)_{uv}=(A^2E)_{uv}
 =de+\sum_{w\ne u}(A^2)_{uw} E_{wv}\le de+f,
\]
so the total surplus over the desired line sums is at most $f$.

Decrease the entries in each row until its sum equals $e$. Trim any column still exceeding $e$ to that value. The column operation removes at most $f$ in total because the original column surpluses were nonnegative with sum at most $f$. The remaining array has mass at least $de-f$ and line sums at most $e$.

Zero all rows and columns corresponding to bad edges at $u,v$. This removes at most $4f$ lines. For any repeat $w\ne v$ of $u$, there is at most one $q$ adjacent to both $w$ and $v$. Delete all such columns too, at most $f$ of them. The surviving mass is at least $de-f-5fe$. Dividing by $e\ge1$ gives the asserted bound and properties.
\end{proof}

\subsection{Moving a weighted sequence}
Let $A_a$ be the zero-one matrix of pairs at distance $a$ and give $v=(v_0,v_1,v_2,v_3)$ weight
\[
 W(v)=E_{v_0v_1} E_{v_1v_2} E_{v_2v_3}.
\]
For $W(v)>0$, a move chooses $p_i\sim v_i$ for each $i$, multiplying the incoming weight by
\[
 h(v,p)=\prod_{i=1}^3 H(v_{i-1},v_i)_{p_{i-1}p_i}.
\]
In particular $W(v)h(v,p)\le W(p)$. We may forbid one prescribed choice of $p_0$ and one of $p_3$.

\begin{lemma}\label{move}
The sum of $h(v,p)$ over the allowed moves is at least $d-18f-2$. Furthermore
\begin{equation}\label{transport}
 (d-18f-2)^r\tr(A_a E^3)\le nf^3
\end{equation}
when $d>18f+2$.
\end{lemma}
\begin{proof}
Before excluding endpoints the sum is the mass of a product of three matrices from Lemma~\ref{kernel}. Each partial product has row and column sums at most one. Multiplying such a matrix $B$ by the next factor $H$ decreases its mass by
\[
 \sum_j\left(\sum_i B_{ij}\right)\left(1-\sum_l H_{jl}\right)
 \le 6f.
\]
Starting from the identity loses at most $18f$. Excluding a row and a column loses at most two more.

Begin with each positive-weight sequence whose endpoints have distance $a$. Its endpoints determine a unique path of length $a$, by girth. At the first move exclude the step from each endpoint toward the other along this path. At each subsequent move exclude a reversal of the previous step at each end. After $r$ moves the two endpoint histories joined by the original path form a nonbacktracking path of length $2r+a=k$. The endpoint histories only use edges outside the bad set. By \eqref{good} the final two endpoints determine this entire path, including its orientation from the zeroth vertex to the third.

We must recover the two interior histories as well. Given a moved sequence $p$ and the old first vertex $v_0$, the old second vertex $v_1$ is the unique neighbor of $p_1$ that is a repeat of $v_0$. This follows from the third property of Lemma~\ref{kernel}. With $v_1$ recovered, use $p_2$ to recover $v_2$, and continue to $v_3$. Repeating backwards reconstructs the entire history. The matrices are fixed once and for all for each ordered pair, so there is no further choice of data to recover.

The initial mass is $\tr(A_aE^3)$. At each step the total mass transferred from each history is at least $d-18f-2$ times its incoming mass. No two positive histories reach the same final sequence, and each final weight is at most its unrestricted weight $W$. The total unrestricted weight is $\one^t E^3\one=nf^3$. This proves \eqref{transport}.
\end{proof}

\subsection{Counting triples by their middle vertices}
For fixed ordered endpoints $x,y$, list the $b=b_{xy}$ paths of length $k$. On path $i$ write $u_i$ for its vertex at distance $r$ along it from $x$, and $v_i$ for the corresponding vertex measured from $y$. The part between them has length $a$. The next argument explains why it is useful to allow the joining path in Lemma~\ref{move} to have either of two lengths.

\begin{lemma}\label{triples}
One has
\[
 \sum_{x,y} b_{xy}(b_{xy}-1)(b_{xy}-2)\le\tr(A_a E^3).
\]
\end{lemma}
\begin{proof}
For every ordered triple of distinct paths $i,j,l$ choose the sequence
\[
               u_i,\quad v_j,\quad u_l,\quad v_i .
\]
The two paths $i,j$ form a cycle of length $2k$, and $u_i,v_j$ are opposite vertices on it, since $r+(k-r)=k$. The other consecutive pairs are repeats by the same argument. The endpoints have distance $a$, since an alternative shorter path would violate girth. Thus the sequence contributes at least one to the trace.

The length-$2r$ path through $x$ from $u_i$ to $u_l$ is unique. Indeed $2r\le k-1$ and two such paths would give a cycle of length at most $2k-2$. Its midpoint recovers $x$. The midpoint between $v_j$ and $v_i$ recovers $y$ in the same way. Once $x,y$ are known, any indicated interior vertex determines its path because the paths have disjoint interiors. The ordered triple can therefore be recovered even when all endpoint pairs are counted together.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{moment}]
There is at most one walk of length less than $k$ between a given pair, whence $E_{xy}\le b_{xy}$. For nonnegative integers $e\le b$ one has
\[
 e^2\le 2e+b(b-1)(b-2).
\]
For $e\le2$ this is immediate, and for $e\ge3$ compare $e(e-2)$ with $e(e-1)(e-2)$. Sum and apply Lemmas~\ref{triples} and \ref{move}. This gives \eqref{boundS}. If $f=o(d)$, Lemma~\ref{regularity} supplies the hypotheses for large $d$ and $r\ge2$ gives $f^2/(d-18f-2)^r=o(1)$.
\end{proof}

\begin{remark}
The gain of two powers in the denominator first becomes available at radius five. At radius six the joining path has length two and the same gain is retained. Taking the central vertex alone at even radius would make the reconstruction of a nonbacktracking path from the two end histories require an additional restriction at the first move.
\end{remark}

\section{Spectral clusters and their centers}\label{roots}

Assume for this section and the next that $k\ge5$ and
\begin{equation}\label{smallf}
 f=o(d^{\lfloor k/2\rfloor}).
\end{equation}
The graph thus has the properties of Lemma~\ref{regularity}. We work with $x=\sqrt z$ and $t=x^{-1}$.

\subsection{The limiting path}
Put $p_j(Y)=x^{-j}P_j(xY)$. The recurrence \eqref{recurrence} becomes $p_j=Yp_{j-1}-p_{j-2}$, and
\begin{equation}\label{sine}
 p_j(2\cos\theta)=\frac{\sin((j+1)\theta)}{\sin\theta}.
\end{equation}
Indeed, summing $e^{\mathrm i(j-2l)\theta}$ for $0\le l\le j$ gives the right side and satisfies the recurrence with initial values $1,2\cos\theta$. These polynomials are the Chebyshev polynomials of the second kind evaluated at $Y/2$. Write $p=p_k$, $g=p_{k-1}$. Then
\[
 x^{-k} F(xY)=p(Y)+t g(Y).
\]
Use the following notation for the simple roots of $p$ and their associated weights, for $1\le i\le k$,
\begin{equation}\label{alpha}
 \theta_i=\frac{\pi i}K,\quad
 \alpha_i=2\cos\theta_i,\quad u_i=\alpha_i^2,\quad
 c_i=\frac{4-u_i}{2K}=\frac{1-\cos(2\theta_i)}K .
\end{equation}
Here $K=k+1$ also when $k=5$. The adjacency matrix of the path on $k$ vertices has orthonormal eigenvectors
\[
 \left(\sqrt{2/K}\sin(j\theta_i)\right)_{1\le j\le k}
\]
with eigenvalues $\alpha_i$, by the sine addition formula and the vanishing boundary values at $0,K$. The sum of the squared sines is $K/2$ by summing a geometric progression. The vector $\cvec=(c_i)$ therefore records its spectral measure at the first vertex. In particular, writing $\un=\one/k$ in $\R^k$,
\begin{equation}\label{weights}
 \sum_i c_i=1,\qquad
 \|\cvec\|^2=\frac{3}{2K},\qquad
 \|\cvec-\un\|^2=q.
\end{equation}
For the middle identity include the zero term $i=0$ in the sum of $(1-\cos(2\theta_i))^2$ and use that the means of the cosine and its square are $0$ and $1/2$.

\subsection{Location and expansion}
The real analytic implicit function theorem at the simple roots of $p$ gives $k$ distinct real roots $r_i(t)$ of $p+tg$ for sufficiently small real $t$, with $r_i(0)=\alpha_i$. Let $\xi_i=xr_i(t)$ be the corresponding roots of $F$. Assign each nonprincipal eigenvalue $\lambda$ to the cluster of its nearest $\xi_i$. Ties may provisionally be settled arbitrarily.

\begin{lemma}\label{loc}
For every assigned eigenvalue one has
\begin{equation}\label{narrow}
 |\lambda-\xi_i|\ll_k |\mu|x^{1-k}.
\end{equation}
In particular $\lambda/x=\alpha_i+o(1)$ uniformly, and the assignment is eventually unique.
\end{lemma}
\begin{proof}
The pairwise distances of the $\xi_i$ are bounded below by a positive constant times $x$. By the triangle inequality and the nearest-root choice all factors other than $\lambda-\xi_i$ in $F(\lambda)$ have absolute value at least half this lower bound. Division gives \eqref{narrow}. Now use $|\mu|\le f=o(x^k)$.
\end{proof}

The constant term of each center is the negative of its path weight, as in \cite{OD}. We will also need two further coefficients.

\begin{lemma}\label{expansion}
The centers have convergent Laurent expansions in $1/x$ with algebraic coefficients. Specifically,
\begin{align}
 \xi_i&=\alpha_i x-c_i+w_i/x+e_i/x^2+O_k(x^{-3}), \label{centers}\\
 w_i&=\beta\alpha_i c_i,\qquad
 e_i=\gamma c_i(1-u_i), \label{wey}\\
 \beta&=\frac{2K-3}{4K},\qquad
 \gamma=\frac{(K-1)(K-2)}{3K^2}. \nonumber
\end{align}
\end{lemma}
\begin{proof}
Suppress the index and evaluate derivatives at $\alpha$. If one adds a term $v t^j$ to an approximation to $r_i(t)$ of constant term $\alpha$, the coefficient at $t^j$ in $p(r_i(t))+t g(r_i(t))$ increases by $v p'(\alpha)$ for every $j\ge1$. This proves algebraicity recursively. For the first three orders the equations are
\begin{align*}
 p' c&=g,\\
 p' w&=g'c-\tfrac12 p''c^2,\\
 p' e&=p''cw+\tfrac16 p'''c^3-g'w-\tfrac12 g''c^2.
\end{align*}
The first and second derivatives in \eqref{sine}, using $d/dY=-(2\sin\theta)^{-1}d/d\theta$ at $Y=2\cos\theta$, give
\begin{align*}
 2K g(Y)&=(4-Y^2)p'(Y)+kYp(Y),\\
 0&=(4-Y^2)p_j''(Y)-3Yp_j'(Y)+j(j+2)p_j(Y).
\end{align*}
For clarity, put $h=4-u$. These equations and their derivatives imply
\begin{align*}
 \frac{g}{p'}&=\frac{h}{2K},&
 \frac{p''}{p'}&=\frac{3\alpha}h,&
 \frac{g'}{p'}&=\frac{\alpha}{2},\\
 \frac{p'''}{p'}&=\frac{15u}{h^2}-\frac{K^2-4}{h},&
 \frac{g''}{p'}&=\frac{3u/2-K(K-2)c}{h}.
\end{align*}
In the equation for $w$ this gives $w=\alpha c(1/2-3/(4K))$. In the equation for $e$ divide by $c$ and use $h=2Kc$ to get
\[
 \frac e c=
 \beta u\left(\frac3{2K}-\frac12\right)
 +\frac{15u-(K^2-4)h}{24K^2}
 -\frac{3u-(K-2)h}{8K}.
\]
Replacing $h$ by $4-u$ gives $\gamma(1-u)$.
\end{proof}

\begin{remark}
The geometric-sum recurrence and the simple-root coefficient rule are elementary. Related formulations in the anonymous $\mathrm{GL}_n$ project \cite{GL} motivated the use of a common expansion in the radius. All identities needed here follow from the displayed equations.
\end{remark}

\subsection{The actual cluster proportions}
Let $\pi_i$ be the number of eigenvalues on $\one^\perp$ assigned to $\xi_i$, including multiplicities, divided by $n-1$. Write $\pi=(\pi_i)$.

\begin{lemma}\label{proportion}
Under \eqref{smallf} one has
\[
 \pi=\cvec+O_k(x^{-1}+f x^{-k}).
\]
\end{lemma}
\begin{proof}
For $0\le j\le k-1$ count closed walks of length $j$ in the regular graph. Repeatedly remove consecutive reversed edges. Any nonempty reduced closed walk contains a cycle of length at most $j$, impossible by girth. Equivalently the walks lift to closed walks starting at a fixed root in the infinite $d$-regular tree. One can see the lift directly by recording a stack of the edges that remain after each reduction. Whenever the stack is nonempty there is exactly one next edge that removes its last entry and $z$ choices that add a new entry. There are $d$ choices from an empty stack.

The stack sizes trace nonnegative unit-step paths beginning and ending at zero. For each such path of length $j$ there are $j/2$ up-steps. Its contribution after division by $x^j$ is $(d/z)^l=1+O_k(z^{-1})$, where $l$ counts up-steps from zero. No path can reach height $k$ at these lengths. Consequently the number of such paths is exactly the number of closed walks of length $j$ at the first vertex of the $k$-vertex path. For odd $j$ both counts are zero. Thus
\[
 \frac1n\tr (A/x)^j=\sum_i c_i\alpha_i^j+O_k(z^{-1}).
\]
Removing the constant vector costs $O_k(d^{j/2-k})$ since $n\sim d^k$. Renormalizing by $n-1$ preserves the displayed error.

On each cluster, Lemmas~\ref{loc} and \ref{expansion} imply
\[
 (\lambda/x)^j=\alpha_i^j+O_k(x^{-1}+fx^{-k}).
\]
The $k$ equations for $j=0,\ldots,k-1$ now give the assertion by invertibility of the fixed Vandermonde matrix on the distinct $\alpha_i$.
\end{proof}

\section{What the discriminant permits}\label{disc}

\subsection{Weighing the irreducible factors}
Factor the characteristic polynomial with its principal root removed,
\[
 \frac{\det(XI-A)}{X-d}=\prod_Q Q(X)^{m_Q}.
\]
The factors are distinct monic irreducibles over $\Q$, integral by Gauss's lemma and separable in characteristic zero. For a factor of degree $D=D_Q$ let $n_i$ be the number of its roots in cluster $i$. Define
\[
 v_Q=(n_i/D)_{i=1}^k,\quad
 \omega_Q=\frac{m_Q D}{n-1},\quad
 S_Q=\frac1D\sum_{\lambda:\,Q(\lambda)=0}(1+F(\lambda)^2).
\]
Within one factor we count each root once. The added one permits logarithms even for a factor of $F$. With this convention
\begin{equation}\label{average}
 \sum_Q\omega_Q=1,\qquad
 \sum_Q\omega_Q v_Q=\pi,\qquad
 \sum_Q\omega_Q S_Q\le 1+\frac{nS}{n-1}.
\end{equation}
The last relation follows from \eqref{spec}. In particular, the mass assigned to a factor is proportional to the number of eigenvalues represented by it.

\begin{lemma}\label{discriminant}
For every $D\ge2k$ set
\[
 B_Q=\|v_Q\|^2-1/D .
\]
Then $1/(2k)\le B_Q\le1$ and
\begin{equation}\label{discbound}
 0\le \tfrac12(1-1/D)\log z
     -\tfrac{k}{2} B_Q\log z+\tfrac12 B_Q\log S_Q+O_k(1)
\end{equation}
uniformly in $Q$.
\end{lemma}
\begin{proof}
There are $D^2 B_Q=\sum_i n_i(n_i-1)$ ordered pairs of distinct roots in the same cluster. The stated bounds on $B_Q$ follow from Cauchy--Schwarz and $\sum n_i=D$. By \eqref{narrow}, for such a pair
\[
 |\lambda-\lambda'|^2\ll_k
 z^{1-k}\big(F(\lambda)^2+F(\lambda')^2\big).
\]
Each root occurs in at most $2D$ positions in the sum over pairs. Thus the root mean square of these distances is at most a constant times $z^{(1-k)/2}\sqrt{S_Q}$. All other distances are $O_k(\sqrt z)$.

The absolute discriminant is a positive integer and equals the product of the distances over all ordered distinct pairs. The geometric mean of the within-cluster distances is at most their root mean square. Therefore
\[
 1\le |\operatorname{disc} Q|^{1/D^2}
 \le C_k z^{(1-1/D)/2}\big(z^{-k/2}\sqrt{S_Q}\big)^{B_Q}.
\]
Taking logarithms gives \eqref{discbound}.
\end{proof}

\subsection{From a mean square to a ball}
A useful consequence for exponents below the critical scale follows. We state it separately to keep track of the order of choices of two exponents and a degree cutoff.

\begin{prop}\label{ball}
Suppose $S=O(d^{2\rho})$, with $0<\rho<\sigma<k/2$. For any
\[
 \delta'>\frac1{k-2\sigma}-\frac1k
\]
there exists a fixed positive integer $D_0$ such that, after deleting factors of total weight $o(1)$, both of the following hold for all sufficiently large $d$.
\begin{enumerate}
\item Each remaining factor of degree above $D_0$ satisfies
$\|v_Q-\un\|^2\le\delta'$.
\item For each remaining factor of degree at most $D_0$, all of its roots satisfy $|F(\lambda)|\le\sqrt{D_0}\,d^\sigma$.
\end{enumerate}
\end{prop}
\begin{proof}
Discard the factors with $S_Q>d^{2\sigma}$. Their total weight is $O(d^{2\rho-2\sigma})$ by \eqref{average}. The second assertion follows immediately from the definition of $S_Q$. For a retained factor of degree $D\ge2k$, \eqref{discbound} and $\log d=\log z+O(1/d)$ give
\[
 \|v_Q-\un\|^2=B_Q+1/D-1/k
 \le\frac1{k-2\sigma}-\frac1k+\frac1D+O_{k,\sigma}(1/\log z).
\]
Choose $D_0$ large enough to absorb the term $1/D$ using half the slack, then take $d$ large enough to absorb the rest.
\end{proof}

This argument refines the discriminant comparison of \cite{OD}. At radius five it is essential to return to the factor-by-factor estimate \eqref{discbound}. Replacing $S_Q$ by a fixed power of $d$ would lose the information needed at the linear endpoint.

\section{The endpoint at radius five}\label{five}

Suppose $k=5$ and, seeking a contradiction, consider a sequence with $f=o(d)$. In the diameter problem Proposition~\ref{moment} applies. In the girth problem $S=f$. Thus in both cases
\begin{equation}\label{fiveinput}
 \sum_Q\omega_Q S_Q=o(d),\qquad
 \pi=\cvec+O(z^{-1/2}).
\end{equation}
The polynomial in Lemma~\ref{polynomial} is now
\[
 F(X)=X^5+X^4-4zX^3-3zX^2+3z^2X+z^2.
\]
We index the five clusters by $\alpha$ itself. The limiting polynomial $p(Y)=Y(Y^2-1)(Y^2-3)$ and \eqref{centers} give the table
\begin{equation}\label{fiveweights}
 \begin{array}{c|ccc}
 \alpha&c_\alpha&w_\alpha&e_\alpha\\ \hline
 0&1/3&0&5/81\\
 \pm1&1/4&3\alpha/32&0\\
 \pm\sqrt3&1/12&\alpha/32&-5/162 .
 \end{array}
\end{equation}
In particular $\|\cvec\|^2=1/4$. The rationality of the weights makes it possible to use bounded denominators even for a slowly growing degree.

\subsection{An integral relation on the cluster counts}
\begin{lemma}\label{small5}
Suppose $D_Q\le(\log d)^2$ and all roots of $Q$ satisfy $|F(\lambda)|\le d^{3/4}$. Then, uniformly for sufficiently large $d$,
\begin{equation}\label{countrelation}
 2 n_0=n_{\sqrt3}+n_{-\sqrt3},\qquad
 \cvec\cdot v_Q=\frac14-\frac{n_0}{4D_Q}.
\end{equation}
\end{lemma}
\begin{proof}
Put $D=D_Q$, $a=n_1-n_{-1}$, $b=n_{\sqrt3}-n_{-\sqrt3}$. For each root $\lambda$ use its cluster label $\alpha$ in the sums
\begin{align*}
 T_1&=\sum(\lambda+c_\alpha),\\
 T_2&=\sum(\lambda^2-z\alpha^2-c_\alpha^2-2\alpha w_\alpha).
\end{align*}
Both numbers are rational with denominators dividing an absolute constant. The first two power sums are integral by the elementary symmetric functions, $z$ is integral, and all entries of the table that appear in these corrections are rational after multiplying $w_\alpha$ by $\alpha$.

Equations \eqref{narrow} and \eqref{centers} give each root to error $O(z^{-5/4})$ after the $e_\alpha/z$ term, since $d^{3/4}z^{-2}=O(z^{-5/4})$. Hence with
\[
 U=a+b\sqrt3,\qquad W=(3a+b\sqrt3)/32,\qquad X=\sum e_\alpha
\]
we have
\begin{align}
 T_1&=U\sqrt z+W/\sqrt z+X/z+O(Dz^{-5/4}),\label{T1}\\
 T_2&=\sum\left(-2\alpha c_\alpha\sqrt z+
 \frac{2\alpha e_\alpha-2c_\alpha w_\alpha}{\sqrt z}\right)
 +O(D z^{-3/4}).\nonumber
\end{align}
A linear combination removes the leading term of the outer pair. Namely, put $L=-3(T_2+T_1/6)$. Substitution of \eqref{fiveweights} yields
\[
 L=a\sqrt z+\frac{3a/32+(5/27)b\sqrt3}{\sqrt z}
     +O(D z^{-3/4}).
\]
In the outer pair the terms in $w_\alpha$ cancel because $2c_\alpha=1/6$. The nonzero value of $e_\alpha$ leaves the term involving $b$. Squaring gives
\begin{equation}\label{quadratic5}
 L^2-a^2z-\frac{3a^2}{16}=\frac{10}{27}ab\sqrt3+O(D^2 z^{-1/4}).
\end{equation}
Suppose $ab\ne0$. Subtract the displayed irrational term from the left side. The resulting nonzero element of $\Q(\sqrt3)$ has norm of absolute value at least a fixed positive constant, by the denominator bound. Its conjugate has size $O(D^2)$ by \eqref{quadratic5}. But its own size is $O(D^2 z^{-1/4})$, and $D^4 z^{-1/4}\to0$. This contradiction proves $ab=0$.

It follows that $U^2$ and $UW$ are rational with bounded denominators. If $U\ne0$, squaring \eqref{T1} gives
\[
 T_1^2-U^2z-2UW=2UX/\sqrt z+O(D^2 z^{-3/4}).
\]
The left side tends to zero and has bounded denominator. It vanishes for sufficiently large $d$. Since $|U|\ge1$ and $X$ has bounded denominator, the resulting estimate $|X|\ll D^2 z^{-1/4}$ forces $X=0$. If $U=0$ then $a=b=W=0$. Equation \eqref{T1} gives first $T_1=0$ and then $X=0$.

The equality $X=0$ is exactly the first relation of \eqref{countrelation}. Relative to a uniform contribution of $1/4$ per root, the central cluster adds $1/12$ and each outer cluster subtracts $1/6$. Thus the net contribution is $-n_0/4$, proving the second relation after division by $D$.
\end{proof}

\subsection{A logarithmic average at the critical scale}
Call $Q$ large if $D>(\log d)^2$. Among the other factors, the total weight failing Lemma~\ref{small5} is $O((\log d)^2d^{-1/2})$. Indeed any such factor has $S_Q\ge d^{3/2}/(\log d)^2$ and we may apply \eqref{fiveinput}. This estimate remains $o(1)$ after multiplication by $\log z$.

For every large $Q$, \eqref{discbound} gives
\[
 0\le \tfrac12\log z-2B_Q\log z+
               \tfrac12 B_Q\log(S_Q/z)+O(1).
\]
Using $\|v_Q\|^2\ge2\cvec\cdot v_Q-1/4$ and $(\log z)/D=O(1)$ now gives
\begin{equation}\label{tangent}
 4\log z\,(\cvec\cdot v_Q-1/4)
 \le \tfrac12 B_Q\log(S_Q/z)+O(1).
\end{equation}
The left side averaged over all factors is $O(z^{-1/2}\log z)=o(1)$. The small factors of Lemma~\ref{small5} contribute nonpositively. The exceptional small factors contribute at most $o(1)$ by their total weight. Subtracting the small-factor contribution and summing \eqref{tangent}, we obtain
\begin{equation}\label{loglower}
 \sum_{Q\ \mathrm{large}}\omega_Q B_Q\log(S_Q/z)\ge-O(1).
\end{equation}

\begin{lemma}\label{largemass5}
Along the proposed sequence the total weight of large factors is bounded away from zero.
\end{lemma}
\begin{proof}
Otherwise pass to a subsequence on which it vanishes in the limit. By \eqref{fiveinput} the factors satisfying Lemma~\ref{small5} would then have combined contribution $1/3+o(1)$ to the central coordinate $\pi_0$. Their combined contribution to $\cvec\cdot\pi$ would be $1/4-1/12+o(1)$ by \eqref{countrelation}. The other factors have vanishing weight and all entries are bounded, contradicting $\cvec\cdot\pi\to1/4$.
\end{proof}

\begin{proof}[Conclusion at radius five]
Set $H=\sum_{Q\ \mathrm{large}}\omega_Q B_Q$. Lemmas~\ref{discriminant} and \ref{largemass5} give $H\gg1$. By concavity of the logarithm, the left side of \eqref{loglower} is at most
\[
 H\log\left(\frac{\sum_{Q\ \mathrm{large}}\omega_Q B_Q S_Q}{zH}\right)
 \le H\log\left(\frac{\sum_Q\omega_Q S_Q}{zH}\right).
\]
This tends to $-\infty$ by \eqref{fiveinput}, a contradiction. Failure of a uniform positive linear bound would produce a sequence with $f/d\to0$. This proves both assertions of Theorem~\ref{main} at radius five.
\end{proof}

\section{Integral points near a quadratic expansion}\label{curves}

We turn to the argument for $k\ge6$. This section is independent of graph theory. For an algebraic number $b$, write $\A b$ for its trace to $\Q$ divided by its degree, equivalently the average under the embeddings of any one number field containing it. This notation is additive because a common field can be used for any finite list of algebraic numbers.

\begin{lemma}\label{integral}
Let $(T,V)\in\Z^2$ run through an infinite sequence with $|T|\to\infty$. Suppose
\begin{equation}\label{near}
 V=P(T)+D/T+B/T^2+O(|T|^{-3+\epsilon}),
 \qquad 0<\epsilon<\tfrac12,
\end{equation}
where $P$ has degree at most two and its coefficients, $D$ and $B$ are fixed real algebraic numbers. Then the coefficients of $P$, together with $D$ and $B$, lie in one number field of degree at most two. Moreover
\[
                         \A D=0.
\]
\end{lemma}

The problem in applying this statement will be to determine which terms in the spectral expansion really have fixed coefficients along a sequence of graphs. The lemma itself uses a weighted monomial construction to force an algebraic curve, followed by a calculation on the smooth model of that curve.

\subsection{The arithmetic inputs}
We use Schmidt's subspace theorem \cite{Schmidt} in the following form \cite[Theorem~2.2]{Bilu}. For $l\ge2$, let $L_1,\ldots,L_l$ be independent linear forms in $l$ variables with real algebraic coefficients. For any $\nu>0$ the nonzero integral vectors $y\in\Z^l$ satisfying
\begin{equation}\label{subspace}
 \prod_{i=1}^l|L_i(y)|<\|y\|_\infty^{-\nu}
\end{equation}
are contained in finitely many proper rational linear subspaces. Vectors on which a form vanishes also cause no problem. The rational points of its kernel span a proper rational subspace.

We use Siegel's theorem \cite{Siegel} in its consequence for an absolutely irreducible affine curve over $\Q$ with infinitely many integral points. On the smooth projective model there are at most two geometric points at infinity. See Bilu, Fuchs, Luca and Pint\'er \cite[Theorem~(S)]{BFLP} and the discussion of branches at infinity in \cite[\S5]{Bilu}. The points counted are the poles of either affine coordinate after passage to the smooth model. This formulation matters when several branches meet at one point of a plane projective closure.

\subsection{Putting infinitely many pairs on a curve}
Fix a large integer $N$ and use the integral vector of monomials
\[
             (T^j V^i)_{(i,j)\in I_N},\qquad
 I_N=\{(i,j)\in\Z_{\ge0}^2:2i+j\le N\}.
\]
Every entry is $O_N(|T|^N)$, and an entry equals $T^N$. In the polynomial space spanned by these monomials the substitution $R=V-P(T)$ preserves the filtration by weighted degree, with $T$ of weight one and $V$ of weight two. The inverse substitution does so too. Thus the monomials $T^jR^i$ with the same indices also form a basis.

Suppose first $D\ne0$. A cancellation in \eqref{near} gives
\[
 Y=TR-D-(B/D)R=O(|T|^{-2+\epsilon}).
\]
For each $(i,j)$ put $l=\min(i,j)$ and form the polynomial
\begin{equation}\label{forms}
 T^{j-l}R^{i-l}Y^l .
\end{equation}
It has leading weighted part $T^jR^i$ in $T,R$, since $TR$ has weight three and the remaining terms of $Y$ have smaller weight. The polynomials are therefore independent linear forms in the original monomial vector. Since $R=O(|T|^{-1})$, their values are bounded by constants times $|T|$ to the powers
\[
                     j-i-(2-\epsilon)l .
\]
The sum of these exponents is negative for $N$ sufficiently large. To verify the sign, divide their average by $N$ and pass to the limit over the triangle
\[
 \{(u,v)\in\R_{\ge0}^2:2u+v\le1\}.
\]
The uniform means of $u$ and $v$ are $1/6$ and $1/3$. The fraction of the triangle with $\min(u,v)\ge w$ is $(1-3w)^2$ for $0\le w\le1/3$, by translation and scaling. Thus the mean of the minimum is $1/9$. Riemann sums give the limit
\[
             \frac16-\frac{2-\epsilon}{9}<0.
\]

If $D=0$, put $Y=T^2R-B=O(|T|^{-1+\epsilon})$. This time take $l=\min(i,\lfloor j/2\rfloor)$ and the polynomials
\[
                 T^{j-2l}R^{i-l}Y^l .
\]
They have the same triangular independence property. As $R=O(|T|^{-2})$, the exponents are $j-2i-(1-\epsilon)l$. The normalized mean of $j-2i$ tends to zero, and the normalized mean of $l$ tends to the strictly positive mean of $\min(u,v/2)$. Hence the required sign holds in this case as well.

Fix $N$ with negative sum $-\omega$ of the exponents. The product bound is $O_N(|T|^{-\omega})$, which implies \eqref{subspace} for $\nu=\omega/(2N)$ and large $|T|$. A proper rational subspace containing infinitely many of the vectors yields a nonzero rational polynomial vanishing on infinitely many of the given pairs. Factor it over $\overline{\Q}$ and choose an irreducible component with infinitely many such points. Any distinct conjugate would intersect this component in only finitely many points by B\'ezout's theorem. Since the points are rational, the component is invariant under conjugation and is defined over $\Q$ after normalizing one nonzero coefficient. Denote this curve by $C$.

\subsection{Recovering the coefficients on the smooth model}
Let $\widetilde C$ denote the smooth projective model. We regard $T,V$ as rational functions on it. The function $T$ is nonconstant by the choice of sequence. After dropping finitely many singular affine points we may lift the sequence to $\widetilde C$. By compactness over $\C$ there is a subsequence approaching a point $P_\infty$ where $T$ has a pole. The union of poles of $T$ and $V$ has cardinality at most two by Siegel's theorem.

For a direct identification of the coefficients, write $P(T)=a_2T^2+a_1T+a_0$. The successive functions
\[
 \frac{V}{T^2},\quad
 \frac{V-a_2T^2}{T},\quad
 V-a_2T^2-a_1T,\quad
 T(V-P(T)),\quad T^2(V-P(T)-D/T)
\]
are regular at $P_\infty$ and have values $a_2,a_1,a_0,D,B$, respectively. Indeed each has the stated finite limit on the subsequence by \eqref{near}, and a meromorphic function with a pole would be unbounded there. Inductively every automorphism of $\overline{\Q}$ fixing $P_\infty$ fixes these values. As the Galois orbit of $P_\infty$ has at most two points, all five coefficients belong to one field of degree at most two.

If $P$ is rational then $V-P(T)$ has bounded denominator and tends to zero. Thus $V-P(T)=0$ eventually on the sequence and $D=0$. Otherwise $P_\infty$ has exactly one distinct conjugate $P_\infty'$. They are the only points at infinity, and both are poles of $T$ of the same order $e$. Write $D'$ for the conjugate coefficient. We justify the last assertion of Lemma~\ref{integral} by residues.

The meromorphic differential $V\,dT$ on $\widetilde C$ is regular away from these two points. At $P_\infty$ take a complex local coordinate $w$ with $1/T=w^e$, possible by extracting an analytic $e$-th root of a local unit. From regularity of the last function above,
\[
 V=P(T)+D/T+O(T^{-2}).
\]
Here the error is a local analytic order bound. The polynomial term times $dT$ is exact and has zero residue. The term $D\,dT/T$ has residue $-eD$ and the error times $dT$ is regular. At $P_\infty'$ the same argument gives residue $-eD'$. The residue theorem on the compact Riemann surface gives $D+D'=0$. This finishes the proof of Lemma~\ref{integral}.

\begin{remark}
The trace-zero conclusion allows irrational $D$. For example, along the positive Pell solutions $V^2-2T^2=1$ one has
\[
 V=\sqrt2\,T+\frac{1}{2\sqrt2\,T}+O(T^{-3}).
\]
There are infinitely many such solutions from powers of $3+2\sqrt2$. The first inverse coefficient has precisely the stated cancellation under conjugation.
\end{remark}

\section{Arithmetic constraints from one spectral trace}\label{trace}

Fix $k\ge6$ and assume \eqref{smallf}. For this section consider factors of degrees at most a fixed $D_0$, all of whose roots satisfy
\begin{equation}\label{bounded}
 |F(\lambda)|\ll d^\sigma,\qquad
 0<\sigma<(k-2)/6.
\end{equation}
The upper endpoint is the one dictated by the squared norm of the path measure. We keep it as a strict inequality. The use of Schmidt's theorem will only concern a fixed finite collection of integer count vectors.

\subsection{Fixing the cluster counts}
For each graph the vectors of cluster counts of the selected factors form a subset of
\[
 \mathcal I=\{a\in\Z_{\ge0}^k:1\le\textstyle\sum_i a_i\le D_0\}.
\]
On a subsequence this subset is fixed, say $\mathcal B$. For each $a\in\mathcal B$ choose one factor realizing it on each graph of the subsequence. No bound on the multiplicity of the chosen factor is needed. We may also adjoin the vector $\one$ by using the roots of $F$ itself, one in each cluster, since $F$ is monic and integral. The extra roots have zero error in \eqref{narrow}.

Define the algebraic numbers
\begin{equation}\label{Ei}
             \EE_i=(4-u_i)(1-u_i),\qquad
             \overline{\EE}_i=\A\EE_i.
\end{equation}
We will use $\overline{\EE}$ for this vector of rational averages. The normalized small-factor vectors are $v=a/\sum_i a_i$ for $a\in\mathcal B$.

\subsection{A common field for the trace coefficients}
\begin{prop}\label{arith}
There is a common field $L_0$ of degree at most two over $\Q$ such that for every such $v$,
\begin{equation}\label{constraints}
 \cvec\cdot v\in L_0,\qquad
 \overline{\EE}\cdot v=0 .
\end{equation}
The field may be taken inside the real cyclotomic field $\Q(\cos(2\pi/K))$.
\end{prop}

\begin{proof}
Let $a$ now be any fixed integer combination of the chosen count vectors. Include negative coefficients if desired. Use the same combination of the sums of the roots in the chosen factors. It gives an integer $T$ on each graph because these sums are negatives of integral polynomial coefficients. Set
\[
 A_1=\sum_i a_i\alpha_i,\quad
 \tau=-\sum_i a_i c_i,\quad
 B_1=\sum_i a_iw_i,\quad
 X=\sum_i a_i e_i=\frac{\gamma}{2K}\sum_i a_i\EE_i.
\]
All these coefficients are fixed on the subsequence. Lemmas~\ref{loc} and \ref{expansion} give a further fixed algebraic coefficient $C_1$ such that
\begin{equation}\label{Aexp}
 T=A_1x+\tau+B_1/x+X/x^2+C_1/x^3+O(x^{-4+\epsilon})
\end{equation}
for some $0<\epsilon<1/2$. Indeed the error in replacing a root by its center is $O(x^{1-k+2\sigma})$. By \eqref{bounded},
\[
 1-k+2\sigma<(1-2k)/3\le -11/3<-7/2.
\]
The tail of the center expansion itself is $O(x^{-4})$. The constants may depend on the chosen integer combination, which is fixed before taking a limit.

If $A_1=0$, the integers $T$ converge to $\tau$, so $\tau$ is integral and $T=\tau$ eventually. By multiplying the remaining expansion successively by $x$ and $x^2$ one obtains $B_1=X=0$. Otherwise $|T|\asymp x$. Write $U=T-\tau$. Inverting \eqref{Aexp} gives
\[
 x=\frac U{A_1}-\frac{B_1}U-\frac{A_1 X}{U^2}
       +\frac{C_2}{U^3}+O(|U|^{-4+\epsilon})
\]
for an algebraic $C_2$. To justify this expansion, insert the trial expression beginning with $U/A_1$ in the rational part of \eqref{Aexp}. Each successive coefficient is obtained by division by $A_1$. The derivative of that rational part tends to $A_1$, so the mean value theorem bounds the inversion error by the order of the substitution error. This reasoning applies on either sign of $T$.

Squaring, and expanding the inverse powers of $U$ in $1/T$, gives an algebraic $C_3$ with
\begin{equation}\label{inverse}
 z=\frac{(T-\tau)^2}{A_1^2}-\frac{2B_1}{A_1}
      -\frac{2X}{T}+\frac{C_3}{T^2}+O(|T|^{-3+\epsilon}).
\end{equation}
Both coordinates $T,z$ are integral. Lemma~\ref{integral} puts the leading and linear coefficients in one field of degree at most two. Their ratio is $-2\tau$. The same lemma gives $\A X=0$ from the coefficient of $1/T$.

We have proved that $\tau$ always has degree at most two, including for all sums of the generators. Two irrational values in different quadratic fields would have a sum of degree four. Indeed their compositum has independent sign changes on the two irrational parts, yielding four distinct conjugates of the sum. Hence all the values lie in a common field $L_0$, generated by them, of degree at most two. By \eqref{alpha} it is in the indicated real cyclotomic field. The second assertion of \eqref{constraints} follows from $\A X=0$ and $\gamma\ne0$ upon dividing by the total count.
\end{proof}

The extra vector $\one$ in this argument gives the same conclusions for $\un$. Its first conclusion also follows from $\sum c_i=1$, and the second will be visible in the Fourier sums below. Keeping the integral combinations in the proof ensures that the field is common to all the bounded-degree patterns.

\section{Positivity and Galois averages}\label{variance}

We now extract quantitative information from \eqref{constraints}. Use the Euclidean inner product on $\R^k$. The vectors $v$ under consideration are probability vectors with rational coordinates. The coordinates $u_i$ of \eqref{alpha} are algebraic numbers. The uniform vector $\un$ will always be printed in bold to distinguish it from these numbers.

\subsection{An inequality for a single pattern}
For one such $v$ set
\[
        R=\sum_i v_i u_i=4-2K\,\cvec\cdot v,\qquad
        r=\A R .
\]
By Proposition~\ref{arith}, $R$ is rational or quadratic. The second equality in \eqref{constraints} gives
\begin{equation}\label{varinput}
  \sum_i v_i\A(u_i^2)=5r-4.
\end{equation}

\begin{lemma}\label{varlemma}
One has $1\le r\le4$ and
\[
 |R-r|^2\le(r-1)(4-r).
\]
In particular
\begin{equation}\label{support}
  \cvec\cdot(v-\cvec)\le\frac{3(\sqrt2-1)}{4K}.
\end{equation}
When $R$ is rational the right side can be replaced by zero.
\end{lemma}
\begin{proof}
Apply convexity of the square in every real embedding of the cyclotomic field, using the nonnegative rational weights $v_i$. After averaging and using \eqref{varinput} this gives
\[
 0\le \A((R-r)^2)\le 5r-4-r^2=(r-1)(4-r).
\]
If $R$ is quadratic its two conjugates have equal squared distance from $r$, and if $R$ is rational this distance vanishes. Thus the leftmost variance is exactly $|R-r|^2$.

By \eqref{weights}, $\cvec\cdot(v-\cvec)=(1-R)/(2K)$. To bound $1-R$ put $y=r-1\in[0,3]$. Then
\begin{align*}
 1-R&\le\sqrt{y(3-y)}-y\\
 &\le \tfrac32(\sqrt2-1).
\end{align*}
For the last inequality the vector $(\sqrt{y(3-y)},3/2-y)$ has norm $3/2$, so its scalar product with $(1,1)$ is at most $3\sqrt2/2$. When $R$ is rational, $R=r\ge1$ directly.
\end{proof}

The constraint on the variance uses only the first spectral trace. Its second moment is taken over number field embeddings and the cluster labels, independent of the second moment $S$ of walk multiplicities. The gain over the trivial bound $R\ge0$ will be important at the small values of $K$.

\subsection{Orthogonal directions forced by the field}
Let $L=\Q(\cos(2\pi/K))$. Its degree is $m$, and its Galois group is $(\Z/K\Z)^\times/\{\pm1\}$, by the standard description of real cyclotomic fields \cite[Chapter~2]{Washington}. Indeed a primitive $K$-th root of unity satisfies a quadratic equation over $L$ and is nonreal, so $L$ is the fixed field of complex conjugation. Write $G=\Gal(L/L_0)$ and $g=|G|$. Then $g=m$ for odd $m$ and $g\ge m/2$ otherwise. The conjugates of $\cvec$ have entries
\[
 c_i^{(b)}=\frac{1-\cos(2\pi b i/K)}{K}
\]
for units $b$ taken up to sign. Put
\[
 \overline{\cvec}_G=\frac1g\sum_{\sigma\in G}\sigma\cvec,\qquad
 e_1=\cvec-\overline{\cvec}_G .
\]
For every selected $v$, $\cvec\cdot v$ is fixed by $G$, and hence $e_1\cdot v=0$. Also $e_1\cdot\un=0$.

\begin{lemma}\label{projection}
The direction $e_1$ satisfies
\begin{equation}\label{proj1}
 \|e_1\|^2=e_1\cdot\cvec=\frac{1-1/g}{2K}.
\end{equation}
When $K$ is odd, $\overline{\EE}=0$. When $K$ is even, put $m_2=\varphi(K/2)/2$. Then
\begin{align}
 \overline{\EE}\cdot\un&=0,\quad \overline{\EE}\cdot e_1=0,\quad
 \overline{\EE}\cdot\cvec=1/m, \label{proj2}\\
 \|\overline{\EE}\|^2&=2K(1/m+1/m_2).\label{proj3}
\end{align}
\end{lemma}
\begin{proof}
In scalar products we may append the index $i=0$ when the added term vanishes. For $b$ modulo $K$ write
\[
 y_b(i)=2\cos(2\pi b i/K)\qquad(0\le i<K).
\]
Over these $K$ indices, summing geometric series gives
\[
 \sum_i y_b(i)y_{b'}(i)
 =2K\big(\mathbf1_{b\equiv b'}+\mathbf1_{b\equiv-b'}\big).
\]
For $b$ a unit, $\sum_i y_b(i)=0$. Since $c_i^{(b)}=(2-y_b(i))/(2K)$, two distinct conjugates of $\cvec$ have scalar product $1/K$, and each has squared norm $3/(2K)$. Averaging shows that
\[
 \cvec\cdot\overline{\cvec}_G=\|\overline{\cvec}_G\|^2
 =\frac1K+\frac1{2Kg}.
\]
This proves \eqref{proj1}.

Now $u_i=2+y_1(i)$ and
\[
 \EE_i=(2-y_1(i))(-1-y_1(i))=y_2(i)-y_1(i).
\]
Here the added coordinate of $\EE$ is again zero. The full conjugation average of $y_1$ is the average over $m$ distinct frequencies up to sign. For odd $K$ multiplication by two permutes those frequencies, giving the assertion about $\overline{\EE}$. For even $K$, the frequencies of the conjugates of $y_2$ are disjoint from those of $y_1$ and there are $m_2$ of them. In fact reduction of units modulo $K$ onto the units modulo $K/2$ is surjective. A unit modulo $K/2$ has an odd lift coprime to $K$, by adding $K/2$ if necessary. The two averages therefore have squared norms $2K/m_2$ and $2K/m$ and are orthogonal. Their difference has coordinate sum zero, proving \eqref{proj3} and the first assertion of \eqref{proj2}.

Every conjugate $\cvec^{(b)}$ has inner product $1/m$ with that difference, since $y_b$ occurs in the subtracted average with coefficient $1/m$ and its scalar product with the other frequencies vanishes. Consequently the difference is orthogonal to $e_1$ as well.
\end{proof}

\begin{cor}\label{normal}
There is a nonzero vector $e$ orthogonal to $\un$ and to all the selected bounded-degree vectors, with
\[
       e\cdot\cvec=\|e\|^2=:a_0\le q.
\]
If $m$ is even, $a_0\ge a$ with $a$ given by \eqref{a}.
\end{cor}
\begin{proof}
For odd $K$ take $e=e_1$. For even $K$ take
\[
 e=e_1+\frac{\overline{\EE}\cdot\cvec}{\|\overline{\EE}\|^2}\,
             \overline{\EE}.
\]
The identities follow from \eqref{constraints} and Lemma~\ref{projection}. The upper bound follows by Cauchy--Schwarz on $e\cdot(\cvec-\un)$. For even $K$ the contribution of the second summand to $\|e\|^2$ is
\[
 \frac{m_2}{2K m(m+m_2)} .
\]
The totient formula gives $m_2=m$ when $K\equiv2\pmod4$ and $m_2=m/2$ when $4\mid K$. Together with $g\ge m/2$ this gives \eqref{a}.

To check nonvanishing, $K\ge7$ implies $m\ge2$. If $m$ is odd then $g=m\ge3$. If $m$ is even and at least four then $g\ge2$. The only $K\ge7$ with $m=2$ are $8,10,12$, all even. Indeed $\varphi(K)\le4$ allows only the prime factors $2,3,5$, with exponent at most three on $2$ and at most one on $3,5$. The totient formula on these possibilities gives the stated list. In all three cases the second summand is nonzero.
\end{proof}

\subsection{Combining the two inequalities}
Let $\wvec=\cvec-\un$. A separating functional for the selected vectors will mean a vector $\ell$ with $\ell\cdot\un=0$, $\ell\cdot\cvec>0$ and
\begin{equation}\label{separate}
                         \ell\cdot v\le\ell\cdot\cvec
\end{equation}
for each selected $v$. The squared distance from $\un$ to the hyperplane through $\cvec$ normal to $\ell$ is
\[
                      \mathcal R(\ell)=
                      \frac{(\ell\cdot\cvec)^2}{\|\ell\|^2}.
\]
No such value exceeds $q$, by Cauchy--Schwarz.

\begin{lemma}\label{functional}
Suppose $\cvec\cdot(v-\cvec)\le s$ for every selected vector, with $s\ge0$. Then
\[
                  \ell=\wvec+\frac{s}{a_0}e
\]
is a separating functional with $\mathcal R(\ell)=\mathcal D(q,a_0,s)$. In particular, if $a_0\ge a>0$, the squared distance is at least $\mathcal D(q,a,s)$.
\end{lemma}
\begin{proof}
Since $v$ and $\cvec$ have coordinate sum one and $e\cdot v=0$,
\[
 \ell\cdot(v-\cvec)=\cvec\cdot(v-\cvec)-s\le0.
\]
Also $\ell\cdot\cvec=q+s$ and $\|\ell\|^2=q+2s+s^2/a_0$ by Corollary~\ref{normal}. These formulas imply the claim.
\end{proof}

When $m$ is odd, $L_0=\Q$, and Lemma~\ref{varlemma} permits $s=0$. Thus $\ell=\wvec$ gives the full value $q$. For even $m$, Lemma~\ref{varlemma} permits the value in \eqref{s}. The next section improves this choice where $m=2$.

\begin{remark}
An orthogonal projection alone gives separation of squared size $a_0$. The improvement in Lemma~\ref{functional} follows from
\[
 \mathcal D(q,a_0,s)-a_0
       =\frac{(q-a_0)(q+2s)}{q+2s+s^2/a_0}.
\]
In particular, keeping track of the nonnegative signs of the cluster counts can give a gain even when there is only one independent direction in Corollary~\ref{normal}.
\end{remark}

\section{The three real quadratic cases}\label{special}

For $K=8,10,12$ the field constraint alone allows a trivial group $G$. We show how the second equality in \eqref{constraints} compensates for this. The entries in each column of the following table are grouped by the value of $u_i$. A zero value has one index, while each positive value has two indices with opposite $\alpha_i$. Each pair of irrational values is displayed together.
\[
\begin{array}{c|c|c|c}
 K & u_i & \overline{\EE}_i & a\\ \hline
 8 & 0,\ 2,\ 2\pm\sqrt2 & 4,-2,0 & 1/96\\[2pt]
 10 & 0,\ (3\pm\sqrt5)/2,\ (5\pm\sqrt5)/2 & 4,0,-1 & 1/80\\[2pt]
 12 & 0,\ 1,\ 2,\ 3,\ 2\pm\sqrt3 & 4,0,-2,-2,1 & 1/144
\end{array}
\]
Indeed $u_i=2+2\cos(2\pi i/K)$. Substituting $t\pm\sqrt b$ in $u^2-5u+4$ and averaging gives $t^2-5t+4+b$, which gives the entries including those at $K=10$ with $b=5/4$. For a probability vector $v$ write $p_j$ for its total mass on indices of a given value $j$ of $u_i$.

\subsection{Radii seven and eleven}
For $K=8$ the relation $\overline{\EE}\cdot v=0$ reads $p_2=2p_0$. The remaining values are at least $2-\sqrt2$. Thus
\[
 R\ge 4p_0+(2-\sqrt2)(1-3p_0)\ge 2-\sqrt2 .
\]
It follows that $s=(\sqrt2-1)/16$ is valid in Lemma~\ref{functional}.

For $K=12$ let $p_*$ be the combined mass of the two irrational values. The same orthogonality reads
\[
 p_2+p_3=2p_0+p_*/2.
\]
Since the masses sum to one, $p_*\le2/3$. Therefore
\begin{align*}
 R&\ge p_1+2(p_2+p_3)+(2-\sqrt3)p_*\\
  &=1+p_0+(3/2-\sqrt3)p_*\ge 1-1/6.
\end{align*}
For the last step use $\sqrt3<7/4$. This proves that $s=1/144$ is valid.

\subsection{A directional correction at radius nine}
At $K=10$ the value $u_-=(3-\sqrt5)/2$ is the only positive value below one. Let $\chi$ be the indicator vector of its two indices, $t=\chi\cdot\cvec=(5+\sqrt5)/20$ and $b=(\sqrt5-1)/40$. Then
\begin{equation}\label{deficiency}
 \cvec\cdot(v-\cvec)\le b\,\chi\cdot v.
\end{equation}
In fact the combined mass at $(5\pm\sqrt5)/2$ equals $4p_0$. Each of these values exceeds $1+1/4$ because $\sqrt5<5/2$. Hence their contribution to $R-1$ cancels at least the deficit at zero. The value $(3+\sqrt5)/2$ exceeds one. Only the two indices indicated by $\chi$ can contribute to the remaining deficit, which proves \eqref{deficiency} after division by $2K$.

\begin{lemma}\label{adjust}
For $K=10$ there is a separating functional with $\mathcal R(\ell)$ equal to \eqref{adjusted}, and this value is strictly greater than $2/63$.
\end{lemma}
\begin{proof}
Take
\[
 \ell=\wvec-b(\chi-2\un)+2bt\,\overline{\EE}.
\]
The vector has coordinate sum zero. By \eqref{proj2} we have $\overline{\EE}\cdot\cvec=1/2$, while $\overline{\EE}\cdot v=0$. Consequently \eqref{deficiency} gives
\[
 \ell\cdot(v-\cvec)
 \le b\,\chi\cdot v-b(\chi\cdot v-t)-bt=0 .
\]
The correction $\chi-2\un$ is orthogonal to $\overline{\EE}$ by the table. Also
\[
 \|\chi-2\un\|^2=14/9,\qquad
 \|\overline{\EE}\|^2=20,\qquad 2bt=\sqrt5/100 .
\]
Using $\wvec\cdot(\chi-2\un)=t-2/9$ we get
\[
 \ell\cdot\cvec=q+2b/9,\qquad
 \|\ell\|^2=q+4b/9+14b^2/9+1/100.
\]
This proves the formula. Here $q=7/180$, so subtracting $2/63$ times the denominator from the numerator gives
\[
             -\frac1{25200}+\frac{b}{315}>0
\]
since $b>1/80$. The cancellation of the quadratic terms in $b$ explains why the adjustment on only two coordinates suffices.
\end{proof}

The threshold $2/63$ has a direct interpretation. The radius of the ball in Proposition~\ref{ball} at $\sigma=1$ has squared limit $1/7-1/9=2/63$. The strict inequality above leaves room to choose $\sigma>1$ and still separate that ball from $\cvec$.

\section{Assembly of the bounds}\label{finish}

\subsection{Checking the numerical ranges}
The previous sections give a separating functional with $\mathcal R(\ell)\ge\delta$ for every fixed set of patterns from Section~\ref{trace}, and a normal $e$ as in Corollary~\ref{normal}. In particular $0<\delta\le q$. These facts also hold with no selected patterns, by taking $L_0=\Q$. Since $y\mapsto k^2y/(2(1+ky))$ is increasing for $y>0$, substitution of $q$ yields
\[
 \rho_k\le\frac{k-2}{6},
\]
with equality for odd $m$. The two lower bounds on the exponents in Theorem~\ref{powers} reduce to the comparisons
\begin{align}
 \rho_k>1/2&\quad\Longleftrightarrow\quad
                 \delta>1/(k(k-1)), \label{half}\\
 \rho_k>1&\quad\Longleftrightarrow\quad
                 \delta>2/(k(k-2)). \label{one}
\end{align}

For odd $m$ the formula $(k-2)/6$ gives both claims in their indicated ranges. If $m$ is even and at least four, then $\delta\ge a\ge1/(4K)$ by Lemma~\ref{functional} and the identity following it. The inequality $k(k-1)>4(k+1)$ holds for all $k\ge6$. For $k\ge11$ one also has $k(k-2)>8(k+1)$. The two remaining radii for \eqref{one}, nine and ten, have $m=2$ and $5$ respectively.

For completeness we verify all three cases of $m=2$ without decimal approximations. We use
\begin{equation}\label{simpleD}
 \mathcal D(q,a,s)=q-\frac{s^2(q/a-1)}{q+2s+s^2/a}.
\end{equation}
For fixed $a\le q$ this is decreasing in $s\ge0$ in the weak sense, as follows by dividing the fraction by $s^2$ when $s>0$.
\begin{itemize}
\item For $K=8$ we have $q=5/112$ and $s<1/32$. Thus
\[
 \delta\ge\mathcal D(5/112,1/96,1/32)
 =\frac{(5/112+1/32)^2}{5/112+1/16+3/32}>\frac1{42}.
\]
The last comparison follows by multiplying by $42\cdot224^2$, giving $42\cdot17^2>45\cdot224$.
\item For $K=10$ apply Lemma~\ref{adjust}.
\item For $K=12$ one has $q=3/88$ and $a=s=1/144$. Hence $\delta=(q+s)^2/(q+3s)>q-s>2/99$. The first strict inequality follows since $(q+s)^2-(q-s)(q+3s)=4s^2$.
\end{itemize}
This proves the strict lower bounds. Finally $m\to\infty$ with $K$ by the totient formula. In fact if $\varphi(K)$ were bounded, each prime power $p^b$ exactly dividing $K$ would have $p^{b-1}(p-1)\le\varphi(K)$, bounding both $p$ and $b$. For even $m$ the bounds $(1-2/m)/(2K)\le\delta\le q$ give $k\delta\to1/2$ and for odd $m$ the same limit follows directly. This gives $\rho_k/k\to1/6$.

\subsection{A mean square obstruction}
The conclusion that joins the two graph problems is the following.

\begin{prop}\label{obstruction}
For $k\ge6$ and $0<\rho<\rho_k$ there is no sequence of graphs in either problem with $d\to\infty$ satisfying both
\[
       f=o(d^{\lfloor k/2\rfloor})\qquad\text{and}\qquad S=O(d^{2\rho}).
\]
\end{prop}
\begin{proof}
Suppose such a sequence exists and choose $\rho<\sigma<\rho_k$. The inequality defining $\rho_k$ is arranged so that
\[
 \frac1{k-2\sigma}-\frac1k<\delta.
\]
Choose $\delta'$ strictly between the two sides. Apply Proposition~\ref{ball} and pass to the subsequence of Section~\ref{trace}, fixing the set of bounded-degree patterns. The bound $\sigma<(k-2)/6$ ensures \eqref{bounded}. With \eqref{constraints} established, take $e$ as in Corollary~\ref{normal} and choose a separating functional $\ell$ as in Lemma~\ref{functional}, or Lemma~\ref{adjust} if that gives a larger value for $K=10$. These are fixed vectors along the subsequence.

The retained factors of degree larger than $D_0$ must carry total weight bounded below by a positive constant. Indeed $e\cdot\pi\to e\cdot\cvec=a_0>0$ by Lemma~\ref{proportion}. Every retained factor of degree at most $D_0$ has $e\cdot v_Q=0$. The discarded factors together have weight $o(1)$, and $|e\cdot v_Q|\le\|e\|$ for all $Q$. This proves the assertion regardless of the multiplicities.

For every retained factor of degree above $D_0$,
\[
 \ell\cdot v_Q
 =\ell\cdot(v_Q-\un)\le \|\ell\|\sqrt{\delta'}
 <\|\ell\|\sqrt{\delta}\le \ell\cdot\cvec .
\]
The slack is uniform. The retained bounded-degree factors satisfy the weak inequality \eqref{separate}. Averaging with the weights $\omega_Q$ and using the lower bound for the large-factor mass gives
\[
             \limsup\ell\cdot\pi<\ell\cdot\cvec .
\]
This contradicts Lemma~\ref{proportion}.
\end{proof}

\subsection{Proofs for the two graph problems}
\begin{proof}[Proof of Theorem~\ref{powers}]
Fix $\rho$ as in the statement. If the asserted diameter bound fails along an unbounded sequence of degrees, then $f\le d^\rho$ and $S\le f^2\le d^{2\rho}$. If the girth bound fails, then $f\le d^{2\rho}$ and $S=f$. In both cases
\[
 2\rho<(k-2)/3<\lfloor k/2\rfloor,
\]
so the regularity and girth conclusions of Lemma~\ref{regularity} apply before using the formulas for $S$. Both alternatives contradict Proposition~\ref{obstruction}. The numerical claims were verified at the start of this section.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Radius five was proved in Section~\ref{five}. At all larger radii, choose $1/2<\rho<\rho_k$ to obtain the superlinear excess. For $k\ge9$ choose $1<\rho<\rho_k$ to obtain a superlinear defect as well. One may decrease the exponents to a common positive $\eta_k$ in the formulation of the theorem.

If the positive linear defect bound were false at any $k\ge6$, one could choose a sequence with $f=o(d)$. By Lemma~\ref{regularity} and Proposition~\ref{moment} one would then have $S=o(d)$. Proposition~\ref{obstruction} with $\rho=1/2$ rules this out.
\end{proof}

\subsection{Scope and remaining questions}
The proof gives no effective large-degree threshold from the integral-point argument. The degree cutoff $D_0$ is fixed after a strict choice of $\sigma$. The resulting finite set of patterns is what makes the curve argument applicable. At radius five the different arithmetic argument accommodates the growing cutoff $(\log d)^2$, which is needed to retain a constant-size error in \eqref{tangent}.

The natural comparison $1/(k-2\sigma)=\|\cvec\|^2$ gives $\sigma=(k-2)/6$. At that scale a ball inferred only from the large-degree discriminant already reaches the path measure. Further progress by the same method would require more information about the large factors or a sharper relation between the gap and $S$. The latter possibility is particularly relevant for diameter, since the estimate $S\le f^2$ allows all repetitions in a row to concentrate on one endpoint. In contrast, the girth matrix has $S=f$ exactly.

Finally, these arguments leave the sharp asymptotics of the two additive gaps open. They do not address the regime of fixed degree and increasing radius, nor do they provide constructions meeting the power bounds.


\begin{thebibliography}{99}
\small
\bibitem{ABLS}
N.~Alon, I.~Benjamini, E.~Lubetzky and S.~Sodin,
\href{https://arxiv.org/abs/math/0610550}{Non-backtracking random walks mix faster},
\emph{Commun. Contemp. Math.} \textbf{9} (2007), 585--603.

\bibitem{AHL}
N.~Alon, S.~Hoory and N.~Linial,
The Moore bound for irregular graphs,
\emph{Graphs Combin.} \textbf{18} (2002), 53--57.

\bibitem{GL}
Anonymous, \emph{The $\mathrm{GL}_n$ project}, 2026, sections on power series roots and Chebyshev traces, in particular the coefficient recursion \texttt{seriesRoot}.

\bibitem{BI}
E.~Bannai and T.~Ito,
On finite Moore graphs,
\emph{J. Fac. Sci. Univ. Tokyo Sect. IA Math.} \textbf{20} (1973), 191--208.

\bibitem{BIone}
E.~Bannai and T.~Ito,
Regular graphs with excess one,
\emph{Discrete Math.} \textbf{37} (1981), 147--158.

\bibitem{BB}
J.-C.~Bermond and B.~Bollob\'as,
The diameter of graphs---a survey,
\emph{Congr. Numer.} \textbf{32} (1981), 3--27.

\bibitem{BiggsIto}
N.~L.~Biggs and T.~Ito,
\href{https://doi.org/10.1017/S0305004100057303}{Graphs with even girth and small excess},
\emph{Math. Proc. Cambridge Philos. Soc.} \textbf{88} (1980), 1--10.

\bibitem{Bilu}
Y.~F.~Bilu,
\href{https://numdam.org/item/AST_2008__317__1_0.pdf}{The many faces of the subspace theorem}
[after Adamczewski, Bugeaud, Corvaja, Zannier\ldots],
\emph{Ast\'erisque} \textbf{317} (2008), Exp.~967, 1--38.

\bibitem{BFLP}
Y.~F.~Bilu, C.~Fuchs, F.~Luca and \'A.~Pint\'er,
\href{https://doi.org/10.5486/PMD.2013.5480}{Combinatorial Diophantine equations and a refinement of a theorem on separated variables equations},
\emph{Publ. Math. Debrecen} \textbf{82} (2013), 219--254.

\bibitem{Bollobas}
B.~Bollob\'as,
\emph{Extremal Graph Theory},
London Mathematical Society Monographs \textbf{11}, Academic Press, 1978.

\bibitem{CK}
W.~Cames van Batenburg and S.~Korsky,
\href{https://arxiv.org/abs/2608.03965}{Asymptotically attaining the Moore bound},
arXiv:2608.03965 (2026).

\bibitem{Dam}
R.~M.~Damerell,
On Moore graphs,
\emph{Proc. Cambridge Philos. Soc.} \textbf{74} (1973), 227--236.

\bibitem{EJsurvey}
G.~Exoo and R.~Jajcay,
\href{https://doi.org/10.37236/37}{Dynamic cage survey},
\emph{Electron. J. Combin.}, Dynamic Survey DS16, 2013 revision.

\bibitem{EJ}
L.~C.~Eze and R.~Jajcay,
\href{https://doi.org/10.5614/ejgta.2026.14.1.9}{Analogues of Bermond--Bollob\'as conjecture for cages yield expander families},
\emph{Electron. J. Graph Theory Appl.} \textbf{14} (2026), 139--152.

\bibitem{FH}
W.~Feit and G.~Higman,
The nonexistence of certain generalized polygons,
\emph{J. Algebra} \textbf{1} (1964), 114--131.

\bibitem{FP}
R.~Feria-Pur\'on, M.~Miller and G.~Pineda-Villavicencio,
On graphs of defect at most 2,
\emph{Discrete Appl. Math.} \textbf{159} (2011), 1331--1344.

\bibitem{Garbe2}
F.~Garbe,
On graphs with excess or defect 2,
\emph{Discrete Appl. Math.} \textbf{180} (2015), 81--88.

\bibitem{Garbe}
F.~Garbe,
\href{https://arxiv.org/abs/2611.26037}{An improved Moore bound for girths seven and eleven},
arXiv:2611.26037 (2026).

\bibitem{HS}
A.~J.~Hoffman and R.~R.~Singleton,
On Moore graphs with diameters 2 and 3,
\emph{IBM J. Res. Develop.} \textbf{4} (1960), 497--504.

\bibitem{MS}
M.~Miller and J.~{\v S}ir\'a{\v n},
\href{https://doi.org/10.37236/35}{Moore graphs and beyond: A survey of the degree/diameter problem},
\emph{Electron. J. Combin.}, Dynamic Survey DS14, 2013 revision.

\bibitem{OD}
OpenAI Codex and C.~Davis,
\href{https://itsdavis.com/solved-conjectures/results/moore-fixed-radius/proof/}{Power gaps from the Moore bound},
\href{https://itsdavis.com/}{Solved Conjectures}, written proof, 11 December 2026.

\bibitem{OD3}
OpenAI Codex and C.~Davis,
\href{https://itsdavis.com/solved-conjectures/results/moore-fixed-radius/diameter-three/sequences/}{A six-sevenths power saving at diameter three},
\href{https://itsdavis.com/}{Solved Conjectures}, 27 December 2026.

\bibitem{Schmidt}
W.~M.~Schmidt,
Norm form equations,
\emph{Ann. of Math.} (2) \textbf{96} (1972), 526--551.

\bibitem{Siegel}
C.~L.~Siegel,
\"Uber einige Anwendungen diophantischer Approximationen,
\emph{Abh. Preuss. Akad. Wiss. Phys.-Math. Kl.} (1929), no.~1.

\bibitem{Washington}
L.~C.~Washington,
\href{https://doi.org/10.1007/978-1-4612-1934-7}{\emph{Introduction to Cyclotomic Fields}},
second edition, Graduate Texts in Mathematics \textbf{83}, Springer, 1997.
\end{thebibliography}
\end{document}